\documentclass[11pt]{article}
\usepackage{float}
\usepackage[colorlinks]{pubpaper}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Z}{\mathbb Z}

\title{Latin squares without proper subsquares from blocks of cyclic groups}
\author{Nils Juenemann\\ {\small\href{mailto:arxiv@nilsjuenemann.de}{\texttt{arxiv@nilsjuenemann.de}}}}
\date{December 3, 2026}
\hypersetup{pdftitle={Latin squares without proper subsquares from blocks of cyclic groups},pdfauthor={Nils Juenemann}}

\DeclareMathOperator{\cls}{cls}
\usepackage{tikz}
\usepackage{graphicx}
\usepackage[section]{placeins}
\floatstyle{ruled}
\newfloat{algorithm}{htbp}{loa}
\floatname{algorithm}{Algorithm}
\floatstyle{plain}
\usepackage[noend]{algpseudocode}
\definecolor{clsA}{RGB}{198,219,239}
\definecolor{clsB}{RGB}{253,208,162}
\definecolor{clsC}{RGB}{199,233,192}

\begin{document}
\maketitle

\begin{abstract}
For $n = km$ I study Latin squares of order $n$ built from blocks of the Cayley table of $\Z_m$, with the columns
permuted inside $2k$ sectors. For prime $k$ and splits satisfying an orbit condition I give an exact criterion: the
square has no proper subsquare if and only if it has no intercalate of a particular kind, no residue on which the column
permutation is the same in all blocks, and no coset of a nontrivial proper subgroup of $\Z_m$ that all blocks map into
one of its cosets. For the mirror rule the criterion becomes a condition on shifts; for $k = 2$ and even $m$ it says
that the four shifts are pairwise different and their differences generate $\Z_{m/2}$. Three simple rules satisfy it.
With five explicit squares of orders $8$ to $14$ this gives a new proof, without recursion, of the theorem of Allsop and
Wanless that such squares exist for every order except $4$ and $6$. For $k = 2$ they have the cyclic pattern of a square
of order $8$ on Wanless's home page. The criterion, the classification and the existence proof are formalised in Lean.
\end{abstract}

\section{Introduction}\label{sec:intro}

A \emph{subsquare} of a Latin square $L$ is a submatrix of $L$ that is itself a Latin square. It is \emph{proper} if
its order is at least $2$ and less than the order of $L$, and a subsquare of order $2$ is an \emph{intercalate}.
In the 1970s Hilton conjectured (see \cite{AW}) that for all sufficiently large $n$ there is a Latin square of order $n$ without
proper subsquares; no such square exists for $n = 4$ and $n = 6$. Allsop and Wanless \cite{AW} proved this in the
strongest form: such a square exists for every order except $4$ and $6$. The aim of this note is a new proof by one
explicit family of squares that are built from blocks of the Cayley table of a cyclic group.

\begin{theorem}\label{thm:main}
For every positive integer $n$ other than $4$ and $6$ there is a Latin square of order $n$ without proper subsquares.
For prime $n$ and for every $n \ge 10$ other than $12$ the square can be taken from the class family of
Section~\ref{sec:family}; for $n = 12$ it can be taken from a variant of this family with a different class field.
\end{theorem}

The first sentence is the theorem of Allsop and Wanless, who prove the analogous statement for Latin hypercubes of
every dimension at least two. Before their work the problem had been solved for many orders. Heinrich \cite{Heinrich} constructed
such squares for all orders $pq$ with $p$ and $q$ distinct primes and $pq \ne 6$, and Andersen and Mendelsohn
\cite{AM} generalised her construction to all orders that have a prime factor greater than $3$. Both constructions
start from a direct product of cyclic squares and destroy its subsquares by a small change; Heinrich's survey
\cite[Section~2]{HeinrichSurvey} describes them and the state of the problem in 1991. Wanless \cite[Section~6]{W04} gave, for every odd order, a diagonally cyclic square whose first row consists of
blocks in decreasing order with one entry moved, and checked by computer that it has no proper subsquare for all orders
below $10\,000$; Maenhaut, Wanless and Webb \cite{MWW} proved this for all orders divisible by $3$, and together with
\cite{AM} this settled all odd orders. For the remaining orders $2^a 3^b$ with $a \ge 1$ only isolated squares
were known for a long time, for example of orders $16$ and $18$, found by simulated annealing \cite{EG}. The
construction of Allsop and Wanless for these orders is recursive: it passes from a square of order $\mu$ to squares
of orders $8\mu$ and $9\mu$ and starts from a list of base cases. Lesgourgues and Postle \cite{LP} gave a proof for all
sufficiently large orders by absorption, which also shows that there are many such squares.

What is new here is an exact description of the obstructions in one family. Theorem~\ref{thm:U} below says, under an orbit
condition on the splits, exactly when a square built from blocks of cyclic Cayley tables has a proper subsquare, and Theorem~\ref{thm:mirror} says
exactly which shifts of the mirror rule avoid them; for two classes and even $m$ the answer is that the four shifts are
pairwise different and their differences generate $\Z_{m/2}$ (Corollary~\ref{prop:classify}). Three short rules
satisfy the criterion. They give explicit formulas for all even orders from $16$ on and all
odd composite orders other than $9$, including the orders $2^a 3^b$ that the constructions of \cite{Heinrich} and
\cite{AM} do not reach. Together with five explicit squares of orders $8$ to $14$ this proves Theorem~\ref{thm:main}
without recursion, and the proof is elementary. The proof of the first sentence of Theorem~\ref{thm:main}, including
the five small squares, has been formalised in the proof assistant Lean and checked by its kernel
(Section~\ref{sec:rem}). To my knowledge the criterion, the classification of
the shifts and the rules are new.

The starting point was a square on the home page of Wanless \cite{WanlessHome}: a Latin square of order $8$ without
proper subsquares in which the even numbers occur in cyclic order in each row and the odd numbers occur in cyclic
order in each column. He asks for larger relatives of this square, in particular of orders that are powers of two. The
squares of the family with two symbol classes are such relatives, for every even order from $10$ on except $12$.

The construction was found by reading Wanless's square in a stronger way (Figure~\ref{fig:square16}). In every row its
even numbers fill four cyclically consecutive cells, so the even numbers of the whole square form a cyclic band that
moves from row to row. I first looked for larger squares in which the low symbols form such a band in every row and the
high symbols a band in every column. Filling the bands from the Cayley table of $\Z_m$, with the rows and columns cut
into quarters, gives Latin squares with this pattern, but they have many subsquares. Reversing the order of the high
symbols inside each quarter and shifting the reversed order by a small amount destroyed all of them, and
Corollary~\ref{prop:classify} explains exactly which shifts work. Replacing the two symbol classes by $k$ classes then
led to the odd orders.

The \emph{class family} works as follows. Let $n = km$. The $n$ symbols are cut into $k$ \emph{classes} of $m$ symbols,
the rows and the columns into $k$ blocks of $m$, and every block into a lower and an upper part. A cell gets its class
from the blocks and parts of its row and its column, and in a cell of class $j$ the symbol is $j m + ((r + c) \bmod m)$
for $j = 0$ and $j m + ((r + \beta(c)) \bmod m)$ for $j \ne 0$, where $\beta$ permutes the columns inside each block
part.

The criterion (Theorem~\ref{thm:U}) holds for the whole family when $k$ is prime and every orbit of a nonzero
translation of $\Z_m$ meets both parts. It is exact: the square has no proper subsquare if and only if it has no
intercalate of a particular kind, no residue on which $\beta$ is the same in all blocks, and no coset of a nontrivial
proper subgroup $H$ of $\Z_m$ that $\beta$ maps, in all blocks, into one coset of $H$. A simpler sufficient condition is that $\beta$ moves the
columns of one block part to the next in a way that generates the part (Corollary~\ref{cor:gen}). Two
rows of a subsquare in the same block part translate the symbols of every class. Such translations spread through the
class field and force the subsquare to consist of all rows and columns with residues in cosets of one subgroup. A subsquare with at most one row and one column in every
block part is small, and then a short count, an argument about arithmetic progressions whose terms alternate between
the two parts, and the primality of $k$ leave only intercalates.

Section~\ref{sec:family} defines the family and shows that its squares are Latin. Section~\ref{sec:U} proves the
criterion, and Section~\ref{sec:rules} checks it for three explicit rules and determines exactly which shifts of the
mirror rule work. Section~\ref{sec:main} proves
Theorem~\ref{thm:main}, and Section~\ref{sec:rem} discusses further rules and class fields, the orders $8$, $9$ and $12$,
and the formalisation.

\section{The class family}\label{sec:family}

Throughout the paper $k \ge 1$ and $m \ge 2$ are integers and $n = km$. Rows, columns and symbols are indexed by
$0, 1, \dots, n-1$. It is convenient to write an index as a pair $(h, x)$ with $h \in \Z_k$ and $x \in \Z_m$; the pair
stands for the number $h m + x$, where $h$ and $x$ are read as integers in $\{0, \dots, k-1\}$ and
$\{0, \dots, m-1\}$. I call $h$ the \emph{block} and $x$ the \emph{residue} of the index. For a symbol $(j, v)$ the
number $j$ is its \emph{class} and $v$ its \emph{value}.

A \emph{split} is a number $s$ with $1 \le s \le m - 1$. It cuts $\Z_m$ into the \emph{lower part}
$\{0, \dots, s-1\}$ and the \emph{upper part} $\{s, \dots, m-1\}$. There is a row split $s_r$ and a column split
$s_c$, and the \emph{sector} of a row or column is the pair formed by its block and its part. There are thus $2k$ row
sectors and $2k$ column sectors. For a row $r = (h_r, x_r)$ and a column $c = (h_c, x_c)$ let $\varepsilon(r, c)$ be
$1$ if $r$ is upper and $c$ is lower, and $0$ otherwise, and let
\begin{equation}\label{eq:class}
  \cls(r, c) = h_c - h_r - \varepsilon(r, c) \in \Z_k
\end{equation}
be the \emph{class} of the cell $(r, c)$. Figure~\ref{fig:sectors} shows the classes for $k = 3$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.85cm,y=0.85cm]
  \foreach \h in {0,1,2} {
    \foreach \a in {0,1} {
      \pgfmathtruncatemacro{\R}{2*\h+\a}
      \foreach \g in {0,1,2} {
        \foreach \b in {0,1} {
          \pgfmathtruncatemacro{\C}{2*\g+\b}
          \pgfmathtruncatemacro{\j}{mod(\g-\h-\a*(1-\b)+6,3)}
          \ifnum\j=0 \def\col{clsA}\fi
          \ifnum\j=1 \def\col{clsB}\fi
          \ifnum\j=2 \def\col{clsC}\fi
          \fill[\col] (\C,-\R) rectangle ++(1,-1);
          \node at (\C+0.5,-\R-0.5) {$\j$};
        }
      }
    }
  }
  \draw[gray!60] (0,0) grid[step=1] (6,-6);
  \foreach \t in {0,2,4,6} {
    \draw[thick] (\t,0) -- (\t,-6);
    \draw[thick] (0,-\t) -- (6,-\t);
  }
  \foreach \g in {0,1,2} {
    \node[above] at (2*\g+1,0.35) {\small block $\g$};
    \node[above,font=\scriptsize] at (2*\g+0.5,-0.05) {lower};
    \node[above,font=\scriptsize] at (2*\g+1.5,-0.05) {upper};
    \node[left] at (-0.9,-2*\g-1) {\small block $\g$};
    \node[left,font=\scriptsize] at (0,-2*\g-0.5) {lower};
    \node[left,font=\scriptsize] at (0,-2*\g-1.5) {upper};
  }
  \node[above] at (3,1.0) {column sectors};
  \node[rotate=90] at (-3.0,-3) {row sectors};
\end{tikzpicture}
\caption{The class $\cls(r, c)$ of a cell as a function of the sector of its row and the sector of its column, for
$k = 3$. Each sector is drawn as one square; in the family a lower sector has $s_r$ rows or $s_c$ columns, and an upper sector
$m - s_r$ rows or $m - s_c$ columns. Away from the upper rows the class is $h_c - h_r$; in an upper row the lower columns are shifted by one
block. Every row sector meets each class in one lower and one upper column sector, which is why $K$ is Latin.}
\label{fig:sectors}
\end{figure}

A \emph{column map} is a map $\beta$ from the columns to $\Z_m$ that maps
every column sector injectively into its own part.

\begin{definition}\label{def:family}
The square $K = K(k, m, s_r, s_c, \beta)$ has in row $r$ and column $c$ the symbol
\[
  K(r, c) =
  \begin{cases}
    (0,\, x_r + x_c) & \text{if } \cls(r, c) = 0, \\
    (j,\, x_r + \beta(c)) & \text{if } \cls(r, c) = j \ne 0.
  \end{cases}
\]
\end{definition}

It is useful to write $\beta_0(c) = x_c$ and $\beta_j = \beta$ for $j \ne 0$, so that $K(r, c) = (j, x_r + \beta_j(c))$
with $j = \cls(r, c)$ in all cases. For $k = 1$ the square is the Cayley table of $\Z_m$.

\begin{lemma}\label{lem:latin}
$K$ is a Latin square. In every row the symbols of class $0$ stand in $m$ cyclically consecutive cells and increase by
one from each cell to the next, and in every column the symbols of each class $j \ne 0$ stand in $m$ cyclically
consecutive cells and increase by one from each cell to the next.
\end{lemma}

\begin{proof}
Fix a row $r$ in the block $h$ and a class $j$. By \eqref{eq:class} the columns $c$ with $\cls(r, c) = j$ are the lower
columns of the block $h + j + \varepsilon$, where $\varepsilon = 1$ if $r$ is upper and $\varepsilon = 0$ otherwise,
and the upper columns of the block $h + j$. These are one lower and one upper sector, so their residues run through
$\Z_m$ once, and so do the values of $\beta$ on them. Hence $r$ contains every symbol of class $j$ exactly once.
In the same way the rows $r$ with $\cls(r, c) = j$ for a fixed column $c$ in the block $g$ are the lower rows of the
block $g - j$ and the upper rows of the block $g - j - \varepsilon'$ with $\varepsilon' = 1$ if $c$ is lower; their
residues run through $\Z_m$ once, so $c$ contains every symbol of class $j$ exactly once. For the pattern, the cells
of class $0$ in a lower row of the block $h$ are the $m$ columns of the block $h$, and in an upper row they are the
upper columns of the block $h$ followed by the lower columns of the block $h+1$; in both cases the residue of the column
and hence the symbol increases by one from each cell to the next. The same argument with rows applies to the classes
$j \ne 0$ in a column.
\end{proof}

For $k = 2$ the symbols $0, \dots, m-1$ are the class $0$ and the symbols $m, \dots, 2m - 1$ the class $1$, so the
squares with two classes have Wanless's pattern in the strong form: the low symbols in cyclic order in consecutive
cells of every row, the high symbols in consecutive cells of every column. Figure~\ref{fig:square16} shows the
square of order $16$ from the first rule of Table~\ref{tab:params} next to Wanless's square of order $8$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.46cm,y=0.46cm,baseline=(current bounding box.center)]
  \node[font=\scriptsize] at (0.5,-0.5) {1};
  \node[font=\scriptsize] at (1.5,-0.5) {5};
  \node[font=\scriptsize] at (2.5,-0.5) {3};
  \node[font=\scriptsize] at (3.5,-0.5) {7};
  \fill[clsA] (4,-0) rectangle ++(1,-1);
  \node[font=\scriptsize] at (4.5,-0.5) {2};
  \fill[clsA] (5,-0) rectangle ++(1,-1);
  \node[font=\scriptsize] at (5.5,-0.5) {4};
  \fill[clsA] (6,-0) rectangle ++(1,-1);
  \node[font=\scriptsize] at (6.5,-0.5) {6};
  \fill[clsA] (7,-0) rectangle ++(1,-1);
  \node[font=\scriptsize] at (7.5,-0.5) {8};
  \fill[clsA] (0,-1) rectangle ++(1,-1);
  \node[font=\scriptsize] at (0.5,-1.5) {4};
  \node[font=\scriptsize] at (1.5,-1.5) {7};
  \node[font=\scriptsize] at (2.5,-1.5) {5};
  \node[font=\scriptsize] at (3.5,-1.5) {1};
  \node[font=\scriptsize] at (4.5,-1.5) {3};
  \fill[clsA] (5,-1) rectangle ++(1,-1);
  \node[font=\scriptsize] at (5.5,-1.5) {6};
  \fill[clsA] (6,-1) rectangle ++(1,-1);
  \node[font=\scriptsize] at (6.5,-1.5) {8};
  \fill[clsA] (7,-1) rectangle ++(1,-1);
  \node[font=\scriptsize] at (7.5,-1.5) {2};
  \node[font=\scriptsize] at (0.5,-2.5) {3};
  \node[font=\scriptsize] at (1.5,-2.5) {1};
  \fill[clsA] (2,-2) rectangle ++(1,-1);
  \node[font=\scriptsize] at (2.5,-2.5) {2};
  \fill[clsA] (3,-2) rectangle ++(1,-1);
  \node[font=\scriptsize] at (3.5,-2.5) {4};
  \fill[clsA] (4,-2) rectangle ++(1,-1);
  \node[font=\scriptsize] at (4.5,-2.5) {6};
  \fill[clsA] (5,-2) rectangle ++(1,-1);
  \node[font=\scriptsize] at (5.5,-2.5) {8};
  \node[font=\scriptsize] at (6.5,-2.5) {5};
  \node[font=\scriptsize] at (7.5,-2.5) {7};
  \node[font=\scriptsize] at (0.5,-3.5) {5};
  \node[font=\scriptsize] at (1.5,-3.5) {3};
  \node[font=\scriptsize] at (2.5,-3.5) {7};
  \fill[clsA] (3,-3) rectangle ++(1,-1);
  \node[font=\scriptsize] at (3.5,-3.5) {6};
  \fill[clsA] (4,-3) rectangle ++(1,-1);
  \node[font=\scriptsize] at (4.5,-3.5) {8};
  \fill[clsA] (5,-3) rectangle ++(1,-1);
  \node[font=\scriptsize] at (5.5,-3.5) {2};
  \fill[clsA] (6,-3) rectangle ++(1,-1);
  \node[font=\scriptsize] at (6.5,-3.5) {4};
  \node[font=\scriptsize] at (7.5,-3.5) {1};
  \fill[clsA] (0,-4) rectangle ++(1,-1);
  \node[font=\scriptsize] at (0.5,-4.5) {2};
  \fill[clsA] (1,-4) rectangle ++(1,-1);
  \node[font=\scriptsize] at (1.5,-4.5) {4};
  \fill[clsA] (2,-4) rectangle ++(1,-1);
  \node[font=\scriptsize] at (2.5,-4.5) {6};
  \fill[clsA] (3,-4) rectangle ++(1,-1);
  \node[font=\scriptsize] at (3.5,-4.5) {8};
  \node[font=\scriptsize] at (4.5,-4.5) {5};
  \node[font=\scriptsize] at (5.5,-4.5) {1};
  \node[font=\scriptsize] at (6.5,-4.5) {7};
  \node[font=\scriptsize] at (7.5,-4.5) {3};
  \node[font=\scriptsize] at (0.5,-5.5) {7};
  \fill[clsA] (1,-5) rectangle ++(1,-1);
  \node[font=\scriptsize] at (1.5,-5.5) {6};
  \fill[clsA] (2,-5) rectangle ++(1,-1);
  \node[font=\scriptsize] at (2.5,-5.5) {8};
  \fill[clsA] (3,-5) rectangle ++(1,-1);
  \node[font=\scriptsize] at (3.5,-5.5) {2};
  \fill[clsA] (4,-5) rectangle ++(1,-1);
  \node[font=\scriptsize] at (4.5,-5.5) {4};
  \node[font=\scriptsize] at (5.5,-5.5) {3};
  \node[font=\scriptsize] at (6.5,-5.5) {1};
  \node[font=\scriptsize] at (7.5,-5.5) {5};
  \fill[clsA] (0,-6) rectangle ++(1,-1);
  \node[font=\scriptsize] at (0.5,-6.5) {6};
  \fill[clsA] (1,-6) rectangle ++(1,-1);
  \node[font=\scriptsize] at (1.5,-6.5) {8};
  \node[font=\scriptsize] at (2.5,-6.5) {1};
  \node[font=\scriptsize] at (3.5,-6.5) {3};
  \node[font=\scriptsize] at (4.5,-6.5) {7};
  \node[font=\scriptsize] at (5.5,-6.5) {5};
  \fill[clsA] (6,-6) rectangle ++(1,-1);
  \node[font=\scriptsize] at (6.5,-6.5) {2};
  \fill[clsA] (7,-6) rectangle ++(1,-1);
  \node[font=\scriptsize] at (7.5,-6.5) {4};
  \fill[clsA] (0,-7) rectangle ++(1,-1);
  \node[font=\scriptsize] at (0.5,-7.5) {8};
  \fill[clsA] (1,-7) rectangle ++(1,-1);
  \node[font=\scriptsize] at (1.5,-7.5) {2};
  \fill[clsA] (2,-7) rectangle ++(1,-1);
  \node[font=\scriptsize] at (2.5,-7.5) {4};
  \node[font=\scriptsize] at (3.5,-7.5) {5};
  \node[font=\scriptsize] at (4.5,-7.5) {1};
  \node[font=\scriptsize] at (5.5,-7.5) {7};
  \node[font=\scriptsize] at (6.5,-7.5) {3};
  \fill[clsA] (7,-7) rectangle ++(1,-1);
  \node[font=\scriptsize] at (7.5,-7.5) {6};
  \draw[thick] (0,0) rectangle (8,-8);
  \node[font=\small] at (4,-9) {(a)};
\end{tikzpicture}\hspace{1.2em}\begin{tikzpicture}[x=0.46cm,y=0.46cm,baseline=(current bounding box.center)]
  \foreach \r in {0,...,15} {
    \pgfmathtruncatemacro{\hr}{int(\r/8)}
    \pgfmathtruncatemacro{\xr}{mod(\r,8)}
    \pgfmathtruncatemacro{\u}{\xr>=4 ? 1 : 0}
    \foreach \c in {0,...,15} {
      \pgfmathtruncatemacro{\hc}{int(\c/8)}
      \pgfmathtruncatemacro{\xc}{mod(\c,8)}
      \pgfmathtruncatemacro{\v}{\xc>=4 ? 1 : 0}
      \pgfmathtruncatemacro{\j}{mod(\hc-\hr-\u*(1-\v)+2,2)}
      \ifnum\j=0
        \pgfmathtruncatemacro{\e}{mod(\xr+\xc,8)}
        \fill[clsA] (\c,-\r) rectangle ++(1,-1);
      \else
        \pgfmathtruncatemacro{\e}{8+mod(\xr+4*\v+mod(\hc+2*\v-\xc+8,4),8)}
      \fi
      \node[font=\scriptsize] at (\c+0.5,-\r-0.5) {\e};
    }
  }
  \foreach \t in {4,12} {
    \draw[gray] (\t,0) -- (\t,-16);
    \draw[gray] (0,-\t) -- (16,-\t);
  }
  \draw[thick] (8,0) -- (8,-16);
  \draw[thick] (0,-8) -- (16,-8);
  \draw[thick] (0,0) rectangle (16,-16);
  \node[font=\small] at (8,-17) {(b)};
\end{tikzpicture}
\caption{(a) The square of order $8$ on Wanless's home page \cite{WanlessHome}, with the even numbers shaded. They
stand in four cyclically consecutive cells of every row, in cyclic order; the odd numbers occur in cyclic order in every
column, but not in consecutive cells. (b) The square of order $16$ from the first row of Table~\ref{tab:params}
($k = 2$, $m = 8$, both splits $4$). Shaded cells have class $0$ (symbols $0$ to $7$), white cells class $1$ (symbols $8$
to $15$). Thick lines separate the blocks, thin lines the lower and upper parts. In every row the shaded symbols stand
in eight cyclically consecutive cells in increasing order, and in every column so do the white ones. The square has no
proper subsquare.}
\label{fig:square16}
\end{figure}

The rules of Table~\ref{tab:params} use column maps of one kind. The column part $b$ is the interval $[\ell_b, \ell_b + z_b)$ of
residues with $\ell_0 = 0$, $z_0 = s_c$ for the lower part and $\ell_1 = s_c$, $z_1 = m - s_c$ for the upper part.

\begin{definition}\label{def:mirror}
Let $t(g, b) \in \{0, \dots, z_b - 1\}$ for $g \in \Z_k$ and $b \in \{0, 1\}$. The \emph{mirror rule} with \emph{shifts} $t$
maps the column at position $p$ of the sector $(g, b)$, that is the column $(g, \ell_b + p)$ with $0 \le p < z_b$, to
$\ell_b + ((t(g, b) - p) \bmod z_b)$.
\end{definition}

The mirror rule maps each sector bijectively onto its part, so it is a column map. Table~\ref{tab:params} lists the
parameters used for Theorem~\ref{thm:main}; the shifts are given as $t(g, 0)$ and $t(g, 1)$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{lllll}
\hline
order $n$ & $k$, $m$ & splits $s_r$, $s_c$ & $t(g, 0)$ & $t(g, 1)$ \\
\hline
$4w$, $w \ge 4$ & $2$, $2w$ & $w$, $w$ & $0, 1$ & $2, 3$ \\
$2(2u + 1)$, $u \ge 4$ & $2$, $2u + 1$ & $u$, $u$ & $0, 1$ & $3, 4$ \\
$k(2u + 1)$, $k$ odd prime, $u \ge 2$ & $k$, $2u + 1$ & $u$, $u$ & $[g = 0]$ & $2 + [g = (k-1)/2]$ \\
$p$ prime & $1$, $p$ & & & \\
\hline
\end{tabular}
\caption{Parameters of the class family for Theorem~\ref{thm:main}. For $k = 2$ the shifts are listed for the
blocks $g = 0, 1$; $[\,\cdot\,]$ is $1$ if the condition holds and $0$ otherwise. Shifts are reduced modulo the size
of their part; this matters only for the third rule with $u = 2$, where the upper shift $3$ is $0$. All odd composite orders other than
$9$, and all even orders from $16$ on, are of one of the first three forms.}
\label{tab:params}
\end{table}

\section{A criterion for prime numbers of classes}\label{sec:U}

An intercalate of $K$ is a \emph{cross intercalate} if its two rows lie in different sectors, its two columns lie in
different sectors, and its two symbols have different classes. The criterion needs one condition on the splits.

\begin{theorem}\label{thm:U}
Let $k$ be prime, let $\beta$ be a column map, and suppose that
\begin{enumerate}[label=\textup{(A)}]
\item for every $x \in \Z_m$ and every nonzero $d \in \Z_m$ the orbit $\{x + i d : i \ge 0\}$ meets both row parts and
  both column parts.
\end{enumerate}
Then $K$ has no proper subsquare if and only if
\begin{enumerate}[label=\textup{(\alph*)}]
\item $K$ has no cross intercalate;
\item there is no residue $y$ such that $\beta(g, y)$ is the same for all blocks $g$;
\item there are no subgroup $H$ of $\Z_m$ with $\{0\} \ne H \ne \Z_m$ and residues $x$, $z$ such that
  $\beta(g, x + h) \in z + H$ for all blocks $g$ and all $h \in H$.
\end{enumerate}
\end{theorem}

Each of the three conditions is necessary for a direct reason. A cross intercalate is a proper subsquare. If (b) fails,
the $k$ rows $(h, 0)$ and the $k$ columns $(g, y)$ form a subsquare of order $k$: the class of the cell $((h, 0), (g, y))$
is $g - h - \varepsilon$ with $\varepsilon$ independent of $g$ and $h$, and its symbol $(j, \beta_j(g, y))$ depends only
on the class $j$. If (c) fails, the rows $(h, a)$ and the columns $(g, x + a)$ with $h, g \in \Z_k$ and $a \in H$ form a
subsquare of order $k|H|$, since in these cells the symbols of class $0$ have values in $x + H$ and those of class
$j \ne 0$ have values in $z + H$. These constructions use neither (A) nor the primality of $k$. Cosets and a divisor
condition also govern the subsquares in Wanless's prolongations of cyclic squares: the subsquares of a cyclic square
consist of residue classes \cite[Lemma~2]{W01}, and his exact criterion for a prolongation to have only one proper
subsquare contains a divisor condition of the same kind as (A) \cite[Theorem~2]{W01}.

Condition (c) refers to all subgroups of $\Z_m$. The following corollary replaces (b) and (c) by a condition that
the mirror rule satisfies under a simple condition on the shifts (Lemma~\ref{lem:mirror}). For a column part $P$ and
residues $x, y \in P$, call $y$ a \emph{successor} of $x$ if $\beta(g + 1, y) = \beta(g, x)$ for some block $g$.

\begin{corollary}\label{cor:gen}
Let $k$ be prime, let $\beta$ be a column map, and suppose (A) and
\begin{enumerate}[label=\textup{(\Alph*)}]
\setcounter{enumi}{1}
\item for each column part $P$, every nonempty subset of $P$ that contains the successors of its elements is $P$;
\item both column parts have at least two elements.
\end{enumerate}
Then $K$ has no proper subsquare if and only if it has no cross intercalate.
\end{corollary}

\begin{proof}
If $\beta(g, y)$ is the same for all $g$, then every successor $y'$ of $y$ satisfies $\beta(g + 1, y') = \beta(g + 1, y)$,
so $y' = y$ since $\beta$ is injective on each sector. Hence $\{y\}$ contains the successors of its element, and by (B)
the part of $y$ is $\{y\}$, contrary to (C). This proves (b).

For (c), let $H$, $x$ and $z$ be as there. For each column part $P$ and each block $g$, the map $y \mapsto \beta(g, y)$
sends $(x + H) \cap P$ injectively into $(z + H) \cap P$. Both cosets have $|H|$ elements, so taking both parts together
shows that all these maps are bijections. If $y'$ is a successor of an element $y$ of $(x + H) \cap P$, with
$\beta(g + 1, y') = \beta(g, y)$, then $\beta(g + 1, y')$ lies in $(z + H) \cap P$, which is the image of $(x + H) \cap P$
under $\beta(g + 1, \cdot)$; by injectivity $y' \in x + H$. Thus $(x + H) \cap P$ contains the successors of its
elements. It is not empty, since by (A) the orbit of $x$ under a nonzero element of $H$ meets $P$. By (B) it is $P$, for
both parts, so $H = \Z_m$, contrary to the assumption on $H$. Now Theorem~\ref{thm:U} applies.
\end{proof}

For the proof let $S$ be a subsquare of $K$ of order at least $2$, with set of rows $A$, set of columns $B$ and set of
symbols $\Sigma$, and let $E_j = \{v : (j, v) \in \Sigma\}$ be the values of its symbols of class $j$. Every row of $A$
carries every symbol of $\Sigma$ in exactly one column of $B$, and likewise for columns. In terms of the formula for $K$
this means, for $r \in A$ and $c \in B$,
\begin{equation}\label{eq:E}
  E_j = \{x_r + \beta_j(c') : c' \in B,\ \cls(r, c') = j\} = \{x_{r'} + \beta_j(c) : r' \in A,\ \cls(r', c) = j\},
\end{equation}
where the elements listed are distinct.

\subsection{Translations and the large case}

The proof rests on translations of the sets $E_j$.

\begin{lemma}\label{lem:transl}
If two rows $r \ne r'$ of $A$ lie in the same sector, then $E_j + (x_{r'} - x_r) = E_j$ for every class $j$, and
$x_{r'} - x_r \ne 0$. If two columns $c \ne c'$ of $B$ lie in the same sector, then
$E_j + (\beta_j(c') - \beta_j(c)) = E_j$ for every class $j$, and $\beta_j(c') - \beta_j(c) \ne 0$.
\end{lemma}

\begin{proof}
Rows in the same sector give every column the same class by \eqref{eq:class}, so the cell $(r', c)$ has the class of
$(r, c)$ and the value of $(r, c)$ plus $x_{r'} - x_r$. Hence $E_j + (x_{r'} - x_r) \subseteq E_j$, with equality since
$E_j$ is finite. Two rows of one sector have different residues. The statement for columns is proved in the same way,
using that $\beta$ is injective on each sector.
\end{proof}

If $E_j + d = E_j$, then \eqref{eq:E} shows that for $r \in A$ the values $\beta_j(c')$ of the cells of class $j$ of
$r$ in $B$ form a set invariant under $d$, and so do the residues of the rows of $A$ with a cell of class $j$ in a column
$c \in B$. By (A) such a set meets both parts whenever $d \ne 0$. This gives a \emph{move} that is used repeatedly below: from a
cell of class $j$ of $r$ in $B$ one can move to another cell of class $j$ of $r$ in $B$ whose value of $\beta_j$ is
shifted by any multiple of $d$, in particular into the other part, and back.

\begin{proposition}\label{prop:large}
Assume (A) and (c). If two rows of $A$ or two columns of $B$ lie in the same sector, then $B$ contains every column,
so $S = K$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:transl} there are nonzero $d_0$ and $d$ with $E_0 + d_0 = E_0$ and $E_j + d = E_j$ for all $j \ne 0$.

\emph{Every sector contains a row of $A$.} Let $j$ be a class with $E_j \ne \emptyset$, and let $r \in A$ lie in the
sector $(h, a)$. By the proof of Lemma~\ref{lem:latin} the cells of class $j$ of $r$ lie in the columns of the sectors
$(h + j + a, 0)$ and $(h + j, 1)$, and by (A) both contain a column of $B$. Conversely, a column of $B$ in the sector
$(g, b)$ has its cells of class $j$ in the rows of the sectors $(g - j, 0)$ and $(g - j - (1 - b), 1)$, and both contain a
row of $A$. Applying the first statement to a row in $(h, 0)$ and the second to the column in $(h + j, 1)$ gives a row in
$(h, 1)$; applying them to a row in $(h, 1)$ and to the column in $(h + j + 1, 0)$ gives a row in $(h + 1, 0)$. Hence
every sector contains a row of $A$, and then by the first statement both parts contain a column of $B$.

\emph{Same residue in the next block.} Let $c \in B$ be lower, in the block $g$. A row $r \in A$ in the sector $(g, 0)$
has the cell $(r, c)$ of class $0$. Moving by a multiple of $d_0$ gives a column $c_1 \in B$ with a cell of class $0$ in
$r$ and an upper residue, so $c_1$ lies in the sector $(g, 1)$. A row $r' \in A$ in the sector $(g, 1)$ has a cell of class
$0$ in $c_1$, and moving back gives a column of $B$ with a cell of class $0$ in $r'$ and the residue of $c$; it is lower,
so it lies in the block $g + 1$. If $c$ is upper, the same argument with the rows in $(g, 1)$ and $(g + 1, 0)$ applies.
Thus with $(g, x)$ also $(g + 1, x)$ belongs to $B$, and hence $(g', x) \in B$ for every block $g'$.

\emph{Cosets.} By the previous step $B$ consists of the columns $(g, x)$ with $g \in \Z_k$ and $x$ in a set $X$ of
residues, and $X$ meets both parts. A row $r \in A$ has its cells of class $0$ in the columns with residues in $X$ (in a
lower row the columns of its own block, in an upper row the upper columns of its block and the lower columns of the
next), so $E_0 = x_r + X$ for every $r \in A$. Let $Y$ be the set of residues of the rows of $A$, and $H$ the subgroup
of $\Z_m$ generated by the differences of elements of $Y$. Then $X + H = X$, so $X$ is a union of cosets of $H$ and
$|H| \le |X|$, while $Y$ lies in one coset of $H$ and $|Y| \le |H|$. On the other hand $|A| = |B| = k|X|$, and at most $k$
rows have a given residue, so $|Y| \ge |X|$. Hence $X$ and $Y$ are cosets of $H$, and $A$ consists of all rows with
residues in $Y$. For $c \in B$ the rows of class $1$ in the column $c$ are the rows of two sectors with different parts
(proof of Lemma~\ref{lem:latin}), and their residues in $A$ form $Y$; thus $E_1 = Y + \beta(c)$, and all values
$\beta(c)$ with $c \in B$ lie in one coset of $H$. As $X$ meets both parts, $H \ne \{0\}$, and (c) gives $H = \Z_m$.
Hence $B$ contains every column.
\end{proof}

\subsection{Thin subsquares}

From now on every sector contains at most one row of $A$ and at most one column of $B$; I call such a subsquare
\emph{thin}. A row of $A$ then has at most one column of $B$ in each of its two sectors of class $j$, so each class has
at most two symbols in $\Sigma$.

\begin{lemma}\label{lem:allsectors}
If some class has two symbols in a thin subsquare, then every sector contains a row of $A$ and a column of $B$.
\end{lemma}

\begin{proof}
If $E_j$ has two elements, every row of $A$ has two cells of class $j$ in $B$, in different columns; as the subsquare is
thin, these columns lie in its two sectors of class $j$. Likewise every column of $B$ has rows of $A$ in both of its row
sectors of class $j$. Now the propagation in the first step of the proof of Proposition~\ref{prop:large} applies
without change.
\end{proof}

If every sector meets a thin subsquare, the values of $\beta_j$ on its lower columns form an arithmetic progression,
and (A) forces this progression to be constant.

\begin{lemma}\label{lem:alt}
Suppose that every sector contains exactly one row $\rho(g, b)$ of $A$ and exactly one column $\gamma(g, b)$ of $B$.
Then for every class $j$ and every block $g$,
\[
  \beta_j(\gamma(g + 1, 0)) = \beta_j(\gamma(g, 0)).
\]
\end{lemma}

\begin{proof}
Write $f(g, b) = \beta_j(\gamma(g, b))$ and $x(h, b)$ for the residue of $\rho(h, b)$. The row $\rho(h, 0)$ has its cells of
class $j$ in the columns $\gamma(h + j, 0)$ and $\gamma(h + j, 1)$, and the row $\rho(h, 1)$ in $\gamma(h + j + 1, 0)$ and
$\gamma(h + j, 1)$. Let
\begin{align*}
  a_h &= x(h, 0) + f(h + j, 0), & a'_h &= x(h, 0) + f(h + j, 1), \\
  b_h &= x(h, 1) + f(h + j + 1, 0), & b'_h &= x(h, 1) + f(h + j, 1)
\end{align*}
be the four values. Since each row of $A$ carries every symbol of class $j$, $E_j = \{a_h, a'_h\} = \{b_h, b'_h\}$, and
the Latin property gives $a_h \ne a'_h$, $b_h \ne b'_h$, $a'_h \ne b'_h$ (column $\gamma(h + j, 1)$) and $b_h \ne a_{h+1}$
(column $\gamma(h + j + 1, 0)$). Hence $b'_h = a_h$, $b_h = a'_h$ and $a_{h+1} = a_h$, $a'_{h+1} = a'_h$. With
$D = a'_h - a_h \ne 0$, which does not depend on $h$, the first two equations give
\[
  f(g + 1, 0) = f(g, 0) + 2D \qquad \text{for all } g.
\]
All $f(g, 0)$ lie in the lower part, since $\beta_j$ maps a sector into its part. If $2D \ne 0$, then by (A) some
$f(0, 0) + i \cdot 2D = f(i, 0)$ is upper, a contradiction. Hence $2D = 0$.
\end{proof}

\begin{proposition}\label{prop:onesym}
Assume (A) and (b). In a thin subsquare every class has at most one symbol.
\end{proposition}

\begin{proof}
Otherwise Lemma~\ref{lem:allsectors} applies. Lemma~\ref{lem:alt} with $j = 0$ shows that all lower columns
$\gamma(g, 0)$ have one residue $y$, and with $j = 1$ that $\beta(g + 1, y) = \beta(g, y)$ for all $g$, contrary to
(b).
\end{proof}

Thus in a thin subsquare each symbol of $\Sigma$ has its own class, and the order of $S$ is the number of classes
present. For prime $k$ this number is $k$ as soon as two rows lie in the same part.

\begin{lemma}\label{lem:classes}
If $k$ is prime and two rows of a thin subsquare lie in different blocks and in the same part, then every class has a
symbol in $\Sigma$.
\end{lemma}

\begin{proof}
Let the rows be $r$ and $r'$, in the blocks $h$ and $h'$ and in the same part. If $r$ has a cell of class $j$ in a column
$c \in B$, then by \eqref{eq:class} the cell $(r', c)$ has class $j + h - h'$, since $\varepsilon(r, c) = \varepsilon(r', c)$.
Hence the set of classes present is invariant under adding $h - h' \ne 0$, and since $k$ is prime it is empty or all of
$\Z_k$.
\end{proof}

\begin{proposition}\label{prop:orderk}
Assume (A) and (b). If $k \ge 3$, no thin subsquare has exactly one symbol of every class.
\end{proposition}

\begin{proof}
Suppose that $S$ has the symbol $(j, v_j)$ for every class $j$. Every row of $A$ has exactly one cell of each class in
$B$, and likewise for columns.

\emph{Position.} If $A$ has a lower row $r$ (in the block $h$) and an upper row $r'$ (in the block $h'$), then all columns
of $B$ lie in one part. Indeed, for every block $g$ exactly one of the sectors $(g, 0)$, $(g, 1)$ contains a column of
$B$ (they are the two sectors of class $g - h$ of $r$), and exactly one of $(g + 1, 0)$, $(g, 1)$ does (the two sectors
of class $g - h'$ of $r'$). Thus a lower column in the block $g$ excludes an upper one there and forces a lower column in
the block $g + 1$; by induction all columns are lower, or else none is.

\emph{Different values.} Suppose $v_i \ne v_j$ for two classes $i, j \ne 0$, and put $w = v_i - v_j$. For $c \in B$ let $r$
be the row of $A$ with $\cls(r, c) = j$ and $c'$ the column of $B$ with $\cls(r, c') = i$. Then
$x_r + \beta(c) = v_j$ and $x_r + \beta(c') = v_i$, so $\beta(c') = \beta(c) + w$. Hence the values of $\beta$ on $B$ form
a set invariant under $w$, which meets both parts by (A); so $B$ has columns in both parts. In the same way the
residues of the rows of $A$ are invariant under $-w$, so $A$ has rows in both parts. This contradicts the position
statement.

\emph{Equal values.} Otherwise all classes $j \ne 0$ have the same value $v$. Two rows $r, r' \in A$ have a common column
$c \in B$ in which neither has its cell of class $0$, because $B$ has $k \ge 3$ columns; then
$x_r + \beta(c) = v = x_{r'} + \beta(c)$. Hence all rows of $A$ have one residue $x$, every column $c \in B$ has
$\beta(c) = v - x$ (from its row of class $1$) and residue $v_0 - x$ (from its row of class $0$). These $k$ columns lie in
different sectors of one part, hence in all $k$ blocks: $B$ consists of the columns $(g, y)$ with $y = v_0 - x$, all with
the same value of $\beta$, contrary to (b).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:U}]
The conditions are necessary, as shown after the statement. Conversely, assume (a), (b) and (c), and let $S$ be a
proper subsquare. By Proposition~\ref{prop:large} it is thin, and by
Proposition~\ref{prop:onesym} every class has at most one symbol in $\Sigma$. If two rows of $A$ lie in the same part,
they lie in different blocks, and by Lemma~\ref{lem:classes} every class has exactly one symbol; for $k \ge 3$ this is
excluded by Proposition~\ref{prop:orderk}, and for $k = 2$ the order is $2$. Otherwise $A$ has at most one row in each part,
and again the order is $2$. A subsquare of order $2$ is an intercalate; its rows and columns lie in different sectors as
$S$ is thin, and its two symbols have different classes. This contradicts (a).
\end{proof}

\section{The mirror rule}\label{sec:rules}

For the mirror rule, condition (A) is a condition on the divisors of $m$, cross intercalates come from coincidences of
the values $\mu(c) = x_c + \beta(c)$, and generation is a condition on differences of shifts.

\subsection{Orbits, cross intercalates and the values of \texorpdfstring{$\mu$}{mu}}

\begin{lemma}\label{lem:orbit}
If every proper divisor of $m$ is at most $s$ and at most $m - s$, then every orbit of a nonzero translation of $\Z_m$
meets both parts of the split $s$.
\end{lemma}

\begin{proof}
Let $d \ne 0$ and $g = \gcd(d, m)$, a proper divisor of $m$. By B\'ezout's identity the orbit of $x$ contains $x + jg$ for
every $j$, so it contains every residue congruent to $x$ modulo $g$. An interval of at least $g$ consecutive residues
contains such a residue, and both parts are such intervals.
\end{proof}

Conversely, a part with fewer than $g$ residues misses a coset of $g\Z_m$. Hence (A) holds exactly when the largest proper
divisor of $m$ is at most both parts of both splits. For $m = 2w$ this forces both splits to be $w$; for $m = 2u + 1$ the
splits $u$ satisfy (A), since every proper divisor of $2u + 1$ is at most $(2u + 1)/3 \le u$.

\begin{lemma}\label{lem:cross}
Let $(r, c), (r', c'), (r, c'), (r', c)$ be the cells of a cross intercalate, with $(r, c)$ and $(r', c')$ of class $i$
and the other two of class $j \ne i$. If $0 \in \{i, j\}$, then $\mu(c) = \mu(c')$; otherwise
$2(\beta(c) - \beta(c')) = 0$. If $k$ is odd, then $c$ and $c'$ lie in different parts, exactly one of $r$, $r'$ is upper,
and if $c$ is the lower column, then $2(h_c - h_{c'}) = 1$ in $\Z_k$. If $k$ and $m$ are both odd, then $0 \in \{i, j\}$.
\end{lemma}

\begin{proof}
The equalities of symbols read $x_r + \beta_i(c) = x_{r'} + \beta_i(c')$ and $x_r + \beta_j(c') = x_{r'} + \beta_j(c)$;
subtracting gives the first two statements. By \eqref{eq:class} the two cells in the row $r$ give
$i - j = h_c - h_{c'} - \varepsilon(r, c) + \varepsilon(r, c')$, and the two cells in the row $r'$ give
$j - i = h_c - h_{c'} - \varepsilon(r', c) + \varepsilon(r', c')$. Subtracting and adding these equations gives
\begin{align*}
  2(i - j) &= \varepsilon(r, c') - \varepsilon(r, c) + \varepsilon(r', c) - \varepsilon(r', c'), \\
  2(h_c - h_{c'}) &= \varepsilon(r, c) - \varepsilon(r, c') + \varepsilon(r', c) - \varepsilon(r', c').
\end{align*}
If $c$ and $c'$ lie in the same part, the right side of the first equation is $0$, which is impossible for odd $k$ as
$i \ne j$. If $c$ is lower and $c'$ upper, then $\varepsilon(r, c') = \varepsilon(r', c') = 0$; the first equation gives
$\varepsilon(r', c) \ne \varepsilon(r, c)$, so exactly one of $r, r'$ is upper, and the second gives
$2(h_c - h_{c'}) = \varepsilon(r, c) + \varepsilon(r', c) = 1$. If $k$ and $m$ are odd and $i, j \ne 0$, then
$\beta(c) = \beta(c')$ as $2$ is invertible modulo $m$, which is impossible for columns in different parts.
\end{proof}

For even $m$ the last statement fails, and for odd $k \ge 3$ this always gives a cross intercalate.

\begin{proposition}\label{prop:evenm}
Let $k \ge 3$ be odd and $m$ even. For every column map $\beta$ and all splits, $K$ has a cross intercalate.
\end{proposition}

\begin{proof}
Since $\beta$ maps every sector onto its part, there are a lower column $c$ and an upper column $c'$ with
$\beta(c') = \beta(c) + m/2$, and their blocks can be chosen with $2(h_c - h_{c'}) = 1$, as $2$ is invertible modulo $k$.
Take an upper row $r$ and a lower row $r'$ with $x_r - x_{r'} = m/2$. Then $x_r + \beta(c) = x_{r'} + \beta(c')$ and
$x_r + \beta(c') = x_{r'} + \beta(c)$, because $2 \cdot m/2 = 0$. Choose the blocks of $r$ and $r'$ such that $(r, c)$
and $(r', c')$ have the same class $i$. By \eqref{eq:class} the cells $(r, c')$ and $(r', c)$ then have the classes
$i + h_{c'} - h_c + 1$ and $i + h_c - h_{c'}$, which agree because $2(h_c - h_{c'}) = 1$, and differ from $i$ because
$h_c - h_{c'} \not\equiv 0$. As $k \ge 3$, $i$ can be chosen so that both classes are nonzero. These four cells form a
cross intercalate.
\end{proof}

In particular, for odd prime $k$ the standard field needs odd $m$; this is why the square of order $12$ in the appendix
uses another class field (Section~\ref{sec:rem}).

From now on $\beta$ is the mirror rule. Its values of $\mu$ are easy to compute.

\begin{lemma}\label{lem:mu}
Let $c$ be the column at position $p$ of the sector $(g, b)$, whose shift is $t = t(g, b)$. If $c$ is lower, then
$\mu(c) = t$ for $p \le t$ and $\mu(c) = t + s_c$ for $p > t$. If $c$ is upper, then $\mu(c) = 2 s_c + t$ for $p \le t$
and $\mu(c) = s_c + t$ for $p > t$, modulo $m$. In particular, on each sector $\mu$ takes at most two values, which differ
by $s_c$ and are congruent to the shift modulo every common divisor of $m$ and $s_c$; the second value occurs exactly when
$t < z_b - 1$.
\end{lemma}

\begin{proof}
A lower column has $x_c = p$ and $\beta(c) = (t - p) \bmod s_c$, which is $t - p$ for $p \le t$ and $t - p + s_c$ otherwise.
An upper column has $x_c = s_c + p$ and $\beta(c) = s_c + ((t - p) \bmod (m - s_c))$, which is $s_c + t - p$ for $p \le t$
and $m + t - p$ otherwise. Adding $x_c$ gives the values.
\end{proof}

For the sector $(g, b)$ let $M(g, b)$ be the set of these values.

\subsection{Three rules}

For a column part $P$, the successors of Corollary~\ref{cor:gen} are easy to describe for the mirror rule.

\begin{lemma}\label{lem:mirror}
The mirror rule with shifts $t$ satisfies (B) if for each part $b$ there is a block $g$ with
$t(g + 1, b) + 1 \equiv t(g, b) \pmod{z_b}$.
\end{lemma}

\begin{proof}
Let $(g, x)$ be at position $p$ in its sector. The column $(g + 1, y)$ at position $p - 1$ has $\beta$-value at position
$t(g + 1, b) - (p - 1) \equiv t(g, b) - p \pmod{z_b}$, which is the position of $\beta(g, x)$. Hence the residue at position $p - 1$ is a
successor of the residue at position $p$, and a nonempty set that contains the successors of its elements contains every
residue of the part.
\end{proof}

\begin{proposition}\label{prop:rules}
The squares given by the first three rows of Table~\ref{tab:params} have no proper subsquare.
\end{proposition}

\begin{proof}
Condition (A) holds by the remark after Lemma~\ref{lem:orbit}, and both column parts have at least two elements. In all
three rules Lemma~\ref{lem:mirror} applies: for $k = 2$ with $g = 1$, and for odd $k$ with $g = 0$ in the lower part and
$g = (k - 1)/2$ in the upper part. By Corollary~\ref{cor:gen} it remains to exclude cross intercalates, and by
Lemma~\ref{lem:cross} such an intercalate needs $\mu(c) = \mu(c')$ for two columns in different sectors, which for odd $k$
lie in the sectors $(g, 0)$ and $(g + (k - 1)/2, 1)$. The values of $\mu$ come from Lemma~\ref{lem:mu}.

For $m = 2w$ with shifts $(0, 1)$ and $(2, 3)$, $\mu$ is congruent modulo $w$ to the shift of the sector of the column,
and the four shifts are different modulo $w$ as $w \ge 4$. For $m = 2u + 1$ with shifts $(0, 1)$ and $(3, 4)$ the sets
$M(g, b)$ are contained in $\{0, u\}$, $\{1, u + 1\}$, $\{2, u + 3\}$ and $\{3, u + 4\}$, which are disjoint for $u \ge 4$. For odd
prime $k$ and $h_{c'} = h_c + (k - 1)/2$, the column $c$ lies in the block $0$ exactly when $c'$ lies in the block
$(k - 1)/2$. In that case the values of $\mu$ are $1$ or $u + 1$ on $c$ and $2$ or $u + 3$ on $c'$ (for $u = 2$: $4$ or
$2$); otherwise they are $0$ or $u$ on $c$ and $1$ or $u + 2$ on $c'$. In both cases they differ.
\end{proof}

\subsection{All shifts}

Generation gives sufficient conditions cheaply; the following theorem gives the exact ones, for arbitrary splits. Let
$c$, $c'$ be columns in different sectors with $\mu(c) = \mu(c')$. For $k = 2$, call them a \emph{realisable collision}
if they lie in the same column part, or if $c$ is lower, $c'$ is upper, and $x_{c'} - x_c$ is the difference of two
residues of the row part $a = 1 + h_{c'} - h_c$ (with $0$ for lower and $1$ for upper). For odd $k$, call them a
realisable collision if $c$ is lower, $c'$ is upper and $h_{c'} = h_c + (k - 1)/2$.

\begin{theorem}\label{thm:mirror}
Let $k$ be prime, let $\beta$ be the mirror rule, assume (A), and if $k$ is odd let $m$ be odd. Then $K$ has no proper
subsquare if and only if
\begin{enumerate}[label=\textup{(\arabic*)}]
\item in no part are all $k$ shifts equal;
\item there is no divisor $e > 1$ of $\gcd(m, s_c)$ such that all $2k$ shifts are congruent modulo $e$;
\item there is no realisable collision.
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:U} it suffices to show that (a), (b) and (c) of Theorem~\ref{thm:U} together are equivalent to
(1), (2) and (3). Two columns at the same position of a part in different blocks have the same value of $\beta$
exactly when their shifts agree, so (b) is equivalent to (1).

\emph{Condition (a).} By Lemma~\ref{lem:cross} a cross intercalate has class $0$ in two opposite cells, say $(r, c)$ and
$(r', c')$, and the equalities of symbols say $\mu(c) = \mu(c')$ and $x_r - x_{r'} = x_{c'} - x_c$. For $k = 2$, the
class equations \eqref{eq:class} put $r$ and $r'$ into the part $a$ of the definition if $c$ is lower and $c'$ upper.
If $c$ and $c'$ lie in the same column part, the class equations do not restrict the parts of $r$ and $r'$, and every
difference is realised: $0$ by two rows of one part, and every nonzero difference by an upper and a lower row. For odd $k$, Lemma~\ref{lem:cross} gives the sectors of $c$ and $c'$ and puts $r$ and $r'$ into
different parts; residues of different parts realise every nonzero difference, and $x_{c'} - x_c \ne 0$. Conversely, in
each case the blocks of $r$ and $r'$ can be chosen to satisfy the class equations, so a realisable collision gives a
cross intercalate. Hence (a) is equivalent to (3).

\emph{Condition (c).} Let $H = e\Z_m$ with $1 < e < m$ and $e \mid m$. If $e$ divides $s_c$, then by Lemma~\ref{lem:mu}
$\beta(c) \equiv t - x_c \pmod e$ for every column $c$ in a sector with shift $t$; hence a coset of $H$ is mapped into
one coset of $H$ exactly when all shifts are congruent modulo $e$, and then $x = 0$ works. This gives the equivalence of
(2) with (c) for these $H$. If $e$ does not divide $s_c$, let $\rho = s_c \bmod e \ne 0$ and suppose that $\beta$ maps $x + H$ into $z + H$ in all
blocks. By (A) both parts have at least $e$ residues, so every sector contains columns of $x + H$. Let $p_0 < e$ and
$q_0 < e$ be the first positions of $x + H$ in the lower and in the upper part; then $q_0 \equiv p_0 - \rho \pmod e$. The
values of $\mu$ on the columns of $x + H$ are congruent modulo $e$, and as the two values of $\mu$ in a sector differ by
$s_c \notin H$, the columns of $x + H$ in a sector lie all up to the shift or all beyond it, which I call the type of the
sector. In the first case the shift is at least the last position $L$ of $x + H$ in the part, and $L \ge z_b - e$; by
Lemma~\ref{lem:mu} the value of $\mu$ then lies in $[s_c - e, s_c - 1]$ modulo $m$. In the second case the shift is less
than $p_0$ or $q_0$, and the value lies in $[s_c, s_c + e - 2]$. Each of these two intervals contains at most one
residue of a given class modulo $e$, so the value, and with it the shift, of a sector is determined by its part and its
type. Suppose that both types occur in the lower part, with shifts $t_1 \in [L, s_c - 1]$ and $t_2 \le p_0 - 1$, where
$t_1 \equiv t_2 + s_c \pmod e$. Since $L - s_c \in [-e, -1]$ and $L \equiv p_0 \pmod e$, the residue of $t_1 - s_c$ modulo $e$
lies in $[(p_0 - \rho) \bmod e, e - 1]$, so $(p_0 - \rho) \bmod e \le t_2 \le p_0 - 1$, which forces $p_0 \ge \rho$. In
the same way, both types in the upper part give shifts $t_1 \in [L, m - s_c - 1]$ and $t_2 \le q_0 - 1$ with
$t_2 \equiv t_1 + s_c \pmod e$, so $(q_0 + \rho) \bmod e \le q_0 - 1$, which forces $q_0 \ge e - \rho$. Both cannot hold, since
$p_0 \ge \rho$ gives $q_0 = p_0 - \rho < e - \rho$. Hence in one part all sectors have the same type and the same shift,
contrary to (1). Thus, given (1), (c) is equivalent to (2).
\end{proof}

By the remark after Lemma~\ref{lem:orbit}, for $k = 2$ and even $m$ condition (A) leaves only the splits $m/2$, and the
theorem takes the following form.

\begin{corollary}\label{prop:classify}
Let $k = 2$, $m = 2w$ with $w \ge 3$, and let both splits be $w$. The square $K$ has no proper subsquare if and only if
\begin{enumerate}[label=\textup{(\roman*)}]
\item the four shifts $t(0, 0)$, $t(1, 0)$, $t(0, 1)$, $t(1, 1)$ are pairwise different, and
\item the differences of the four shifts generate $\Z_w$.
\end{enumerate}
\end{corollary}

The shifts $(0, 1)$ and $(2, 3)$ of Table~\ref{tab:params} satisfy both conditions for $w \ge 4$. For $w = 3$ condition
(i) cannot hold, and for $w = 2$ no square of Definition~\ref{def:family} is free (Section~\ref{sec:rem}); thus the
bound $w \ge 4$ cannot be lowered. Counting the shifts with (i) and (ii) by inclusion and exclusion over the subgroups
of $\Z_w$ gives
\[
  \sum_{d \mid w} \nu(d)\, d \, \frac{w}{d} \Bigl(\frac{w}{d} - 1\Bigr) \Bigl(\frac{w}{d} - 2\Bigr) \Bigl(\frac{w}{d} - 3\Bigr)
\]
choices, where $\nu$ is the M\"obius function. For $w = 2^a$ this is $\frac78 w^4 - \frac92 w^3 + \frac{11}{2} w^2$, so
the proportion of good choices tends to $7/8$ as $a$ grows; for $w = 16$ it is about $62$ percent.
Figure~\ref{fig:shifts} shows how small the visible difference between a square with and a square without proper
subsquares is.

\begin{proof}
As $\gcd(2w, w) = w$, condition (2) of Theorem~\ref{thm:mirror} is (ii). By Lemma~\ref{lem:mu}, $\mu(c)$ is congruent
modulo $w$ to the shift of the sector of $c$. Hence, if the shifts are pairwise different, no two columns of different
sectors have the same value of $\mu$, and (1) and (3) hold. Conversely, two equal shifts in one part violate (1). If
$t(g, 0) = t(g', 1) = t$, choose positions $p' < p$ on the same side of $t$ ($p' = 0$, $p = 1$ if $t \ge 1$, and
$p' = w - 2$, $p = w - 1$ if $t = 0$, using $w \ge 3$), let $c$ be the lower column of the block $g$ at position $p$ and
$c'$ the upper column of the block $g'$ at position $p'$. Then $\mu(c) = \mu(c')$, and $x_{c'} - x_c = w + p' - p$ lies
strictly between $0$ and $w$, so it is the difference of two residues of either row part: a realisable collision.
\end{proof}

For odd $m = 2u + 1$ and both splits $u$, a lower sector has $u$ and an upper sector $u + 1$ columns, and by
Lemma~\ref{lem:mu}, read modulo $m$ with $2u \equiv -1$,
\begin{align*}
  M(g, 0) &= \{t(g, 0)\} \cup \{t(g, 0) + u : t(g, 0) \le u - 2\}, \\
  M(g, 1) &= \{t(g, 1) - 1\} \cup \{t(g, 1) + u : t(g, 1) \le u - 1\}.
\end{align*}

\begin{corollary}\label{prop:classify-odd}
Let $m = 2u + 1$ with $u \ge 2$, let both splits be $u$, and let $\beta$ be the mirror rule.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $k = 2$, the square $K$ has no proper subsquare if and only if any two of the four sets $M(g, b)$ are
  disjoint, with two exceptions: $M(g, 0)$ and $M(g + 1, 1)$ may share the value $0$ if $t(g, 0) = 0$ and
  $t(g + 1, 1) = 1$, and the value $2u - 2$ if $t(g, 0) = t(g + 1, 1) = u - 2$.
\item For an odd prime $k$, the square $K$ has no proper subsquare if and only if in each part the $k$ shifts are not
  all equal and $M(g, 0) \cap M(g + (k - 1)/2, 1) = \emptyset$ for every block $g$.
\end{enumerate}
\end{corollary}

\begin{proof}
As $\gcd(2u + 1, u) = 1$, condition (2) of Theorem~\ref{thm:mirror} is empty. For odd $k$, every collision between
$M(g, 0)$ and $M(g + (k - 1)/2, 1)$ is realisable, which gives (ii). For $k = 2$, equal shifts in one part give equal sets
$M$, so (1) follows from (3). Collisions of two sectors in the same column part are realisable by definition, and
those of the two sectors of one block too, since the rows are then upper and the $u + 1$ upper residues realise every
difference modulo $2u + 1$. For the lower sector of the block $g$ and the upper sector of the block $g + 1$ the rows must be lower, and
the $u$ lower residues realise every difference except $\pm u$. For columns at the positions $p$ and $p'$ the difference
is $u + p' - p$, so the collision fails to be realisable exactly when $p' - p \in \{0, 1\}$ for all positions carrying the
common value of $\mu$. By Lemma~\ref{lem:mu} this happens exactly in the two exceptional cases.
\end{proof}

\begin{figure}[ht]
\centering
\begin{minipage}{0.42\textwidth}\centering
  \includegraphics[width=\textwidth]{figures/square64-shifted.png}\\[2pt]
  {\small (a)}
\end{minipage}\hspace{1.5em}
\begin{minipage}{0.42\textwidth}\centering
  \includegraphics[width=\textwidth]{figures/square64-unshifted.png}\\[2pt]
  {\small (b)}
\end{minipage}
\caption{Two squares of order $64$ of the first rule ($k = 2$, $m = 32$, both splits $16$), with one small square per
cell: class $0$ blue, class $1$ orange, brighter for larger values. (a) Shifts $(0, 1)$ and $(2, 3)$ as in
Table~\ref{tab:params}; the square has no proper subsquare. (b) All shifts $0$; by Corollary~\ref{prop:classify} the
square has proper subsquares, for example intercalates. The blue bands are the diagonals of the Cayley table of
$\Z_{32}$, the orange triangles show the reversed order of the mirror rule. The most visible differences are narrow
stripes at the folds of the orange triangles, where the shifts move the wrap of the reversed order by at most three
cells; the entries themselves differ in many more cells.}
\label{fig:shifts}
\end{figure}

The three rules of Table~\ref{tab:params} satisfy the conditions of these corollaries. Independently of the proofs, I
checked Theorem~\ref{thm:mirror} and Proposition~\ref{prop:evenm} by computer against the exact criterion of
Theorem~\ref{thm:U}, for all splits satisfying (A) and all shifts, for $k = 2$ and $m \le 21$ and for $k = 3$ and
$m \le 9$, and on random samples for $m \le 33$; Corollary~\ref{prop:classify-odd} was also checked against a direct
closure test of all shift vectors, for $k = 2$ and $u \le 9$, for $k = 3$ and $u \le 7$, and for $k = 5$ and $u \le 3$.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

For prime $n$ the Cayley table of $\Z_n$ has no proper subsquare: a subsquare with rows $A$ and columns $B$ contains the
symbols $A + B$, and by the Cauchy--Davenport theorem $|A + B| \ge \min(n, 2|A| - 1)$, which exceeds $|A|$ unless
$|A| \le 1$ or $|A| = n$.

An even order $n \ge 16$ is $4w$ with $w \ge 4$ or $2(2u + 1)$ with $u \ge 4$. An odd composite order $n$ other than $9$
has a smallest prime factor $k \ge 3$ and a cofactor $m = n/k \ge k$; $m$ is odd, and $m \ge 5$ unless $n = 9$. For
all these orders Proposition~\ref{prop:rules} gives a square of the class family without proper subsquares. The orders
$1$, $2$, $3$, $5$, $7$, $11$ and $13$ are prime or trivial.

This leaves the orders $8$, $9$, $10$, $12$ and $14$. For each of them the appendix gives an explicit square, and I
checked by computer that it has no proper subsquare. Call a set $R$ of rows, a set $C$ of columns and a set $S$ of
symbols \emph{closed} if every cell of $R \times C$ has its symbol in $S$, if for $r \in R$ and $s \in S$ the column
of $s$ in the row $r$ lies in $C$, and if for $c \in C$ and $s \in S$ the row of $s$ in the column $c$ lies in $R$. The
rows, columns and symbols of a subsquare form a closed triple, so a proper subsquare would contain the smallest closed
triple generated by two of its rows and one of its columns. For every choice of two rows and one column I computed
this smallest closed triple, and it was the whole square each time. The squares of orders $10$ and $14$ belong to the class family, with unequal splits, and the
square of order $12$ to a variant with another class field (Section~\ref{sec:rem}); the square of order $8$ is the one
on Wanless's home page, and the square of order $9$ was found by a random search. This completes the proof.

Algorithm~\ref{alg:square} collects the construction of this proof in one procedure.

\begin{algorithm}[ht]
\caption{A Latin square $K$ of order $n \notin \{4, 6\}$ without proper subsquares. As in Table~\ref{tab:params},
$[P]$ is $1$ if $P$ holds and $0$ otherwise; the values $t(g, b)$ are the shifts of the mirror rule.}
\label{alg:square}
\begin{algorithmic}[1]
\If{$n \in \{8, 9, 10, 12, 14\}$}
  \State \Return the square of order $n$ in the appendix
\ElsIf{$n = 1$ or $n$ is prime}
  \State \Return $K(r, c) = (r + c) \bmod n$ for $0 \le r, c < n$
\ElsIf{$n = 4w$}
  \State $k \gets 2$, $m \gets 2w$, $s \gets w$, and $t(g, 0) \gets g$, $t(g, 1) \gets 2 + g$ for $g \in \{0, 1\}$
\ElsIf{$n = 2(2u + 1)$}
  \State $k \gets 2$, $m \gets 2u + 1$, $s \gets u$, and $t(g, 0) \gets g$, $t(g, 1) \gets 3 + g$ for $g \in \{0, 1\}$
\Else
  \State $k \gets$ the smallest prime factor of $n$, $m \gets n/k$, $s \gets (m - 1)/2$
  \State $t(g, 0) \gets [g = 0]$ and $t(g, 1) \gets 2 + [g = (k - 1)/2]$ for $0 \le g < k$
\EndIf
\For{$0 \le h_r, h_c < k$ and $0 \le x_r, x_c < m$, with $r = h_r m + x_r$ and $c = h_c m + x_c$}
  \State $j \gets (h_c - h_r - [x_r \ge s \text{ and } x_c < s]) \bmod k$
  \If{$j = 0$}
    \State $v \gets x_r + x_c$
  \Else
    \State $(b, \ell, z) \gets (0, 0, s)$ if $x_c < s$, and $(b, \ell, z) \gets (1, s, m - s)$ otherwise
    \State $v \gets x_r + \ell + \bigl((t(h_c, b) - (x_c - \ell)) \bmod z\bigr)$
  \EndIf
  \State $K(r, c) \gets j m + (v \bmod m)$
\EndFor
\State \Return $K$
\end{algorithmic}
\end{algorithm}

\section{Concluding remarks}\label{sec:rem}

\paragraph{Other rules and class fields.} The rules of Table~\ref{tab:params} are not the only ones. The squares of
orders $10$ and $14$ in the appendix are squares of the class family with $k = 2$ and $m = 2u + 1$ for $u = 2$ and
$u = 3$, unequal splits $s_r = u - 1$, $s_c = u$, and the mirror rule with shifts $t(0, 0) = 0$, $t(0, 1) = 2$,
$t(1, 0) = u - 1$, $t(1, 1) = 1$; these splits satisfy (A), and Theorem~\ref{thm:mirror} applies to them. The class field \eqref{eq:class} can be changed as well. In the
\emph{opposite field} a cell $(r, c)$ has class $h_r + h_c$ if $r$ is lower and $h_r - h_c + b$ if $r$ is upper, where
$b = 1$ if $c$ is upper and $b = 0$ otherwise. Every row and every column still meets each class in one lower and one
upper sector, so the square defined as in Definition~\ref{def:family} is Latin. With $k = 3$, $m = 4$, both splits
equal to $2$ and the mirror rule with $t(g, b) = -g \bmod 2$, the opposite field gives the square of order $12$ in the
appendix.

\paragraph{The orders $8$, $9$ and $12$.} No square of Definition~\ref{def:family} of order $8$, $9$ or $12$ is free
of proper subsquares. For $k = 1$ the square is the Cayley table of $\Z_n$, which has a proper subsquare when $n$ is
composite. If $m \in \{2, 3\}$, one column part is a single residue $y$, so $\beta(g, y) = y$ for all $g$; condition (b)
of Theorem~\ref{thm:U} fails, and the construction after Theorem~\ref{thm:U}, which needs neither (A) nor a prime $k$,
gives a subsquare of order $k$. This settles order $9$ and the cases $(k, m) = (4, 2)$, $(4, 3)$ and $(6, 2)$; the case
$(3, 4)$ is excluded by Proposition~\ref{prop:evenm}. For the remaining cases, $(k, m) = (2, 4)$ of order $8$ and
$(2, 6)$ of order $12$, I searched by computer over all splits and all column maps ($264$ and $173\,520$ choices) and
found a proper subsquare in every square, using the closure test of Section~\ref{sec:main}. The search program and its
output are in the repository given below. This is why the orders $8$, $9$ and $12$ are treated by separate squares.

\paragraph{Diagonally cyclic squares.} Blocks in decreasing order with one entry moved, as in the mirror rule, also
occur in the first rows of the diagonally cyclic squares of \cite[Section~6]{W04} and \cite{MWW}. The squares of the
third rule of Table~\ref{tab:params} are nevertheless of a different kind. For a row $r$ let $\pi_r$ map each column
to its symbol in the row $r$, and call the multiset of the cycle types of $\pi_s \pi_r^{-1}$ over all rows $s \ne r$ the
\emph{profile} of $r$. An isotopism conjugates each $\pi_s \pi_r^{-1}$ by its map on the symbols, so it maps the
profile of a row to the profile of its image. A diagonally cyclic square and each of its conjugates have the autotopism
$(x, y, z) \mapsto (x + 1, y + 1, z + 1)$, which is transitive on the rows, so all their rows have the same profile. By
computer, the square of the third rule has at least $15$ different row profiles for every order up to $99$; hence none
of these squares is paratopic to a diagonally cyclic square. The program is in the repository given below.

\paragraph{Latin hypercubes.} For every square $L$ of Theorem~\ref{thm:main}, with the symbols $0, \dots, n - 1$, and
every $d \ge 3$, the array $L(x_1, x_2) + x_3 + \dots + x_d \bmod n$ is a Latin hypercube of dimension $d$ without
proper subhypercubes \cite[Lemmas~4.1 and~4.2]{AW}. The formulas of Table~\ref{tab:params} therefore also give explicit
hypercubes of this kind.

\paragraph{Formalisation.} The first sentence of Theorem~\ref{thm:main} has been formalised in Lean~4 with the library
Mathlib, and all proofs have been checked by the Lean kernel. The formal proof contains Lemma~\ref{lem:latin} (including
the pattern), Theorem~\ref{thm:U} in both directions for every $m$ and every pair of splits, Corollary~\ref{cor:gen},
the lemmas and propositions of Section~\ref{sec:rules}, Theorem~\ref{thm:mirror}, Corollaries~\ref{prop:classify} and~\ref{prop:classify-odd} (by a direct proof from Theorem~\ref{thm:U}, not
through Theorem~\ref{thm:mirror}), the Cayley tables of prime order, and the five squares of the appendix, which are checked
by a closure test whose correctness is proved in Lean. It also checks that the squares of orders $10$ and $14$ are the
squares of the class family described above. Not formalised are the description of the square of order $12$ by the opposite field, and the computer search for the orders
$8$ and $12$. The Lean sources are available, together with the sources of this note, at
\url{https://github.com/totallyunknown/subsquare-free-even-orders}; they build with Lean~4.34.0 and Mathlib (tag v4.34.0) by running
\texttt{lake build} in the directory \texttt{lean}.

\paragraph{Open questions.} The criterion needs $k$ to be prime, and the class field \eqref{eq:class} does not reach
order $12$. This raises two questions: for which class fields does an analogue of Theorem~\ref{thm:U} hold when $k$
is composite, and does one class field give all orders from $10$ on? I do not know a natural family of this kind that
contains the square of order $8$, nor whether Wanless's weaker pattern (cyclic order of the symbols without
consecutive cells) can be realised in order $12$.

\appendix
\section{The squares of orders 8, 9, 10, 12 and 14}\label{sec:app}

\paragraph{}Order $8$: the square on Wanless's home page \cite{WanlessHome}, with the even number $2v + 2$ written as $v$ and the odd number $2v + 1$ as $4 + v$.
\[
\setlength{\arraycolsep}{3pt}\scriptsize
\begin{array}{rrrrrrrr}
4 & 6 & 5 & 7 & 0 & 1 & 2 & 3\\
1 & 7 & 6 & 4 & 5 & 2 & 3 & 0\\
5 & 4 & 0 & 1 & 2 & 3 & 6 & 7\\
6 & 5 & 7 & 2 & 3 & 0 & 1 & 4\\
0 & 1 & 2 & 3 & 6 & 4 & 7 & 5\\
7 & 2 & 3 & 0 & 1 & 5 & 4 & 6\\
2 & 3 & 4 & 5 & 7 & 6 & 0 & 1\\
3 & 0 & 1 & 6 & 4 & 7 & 5 & 2
\end{array}
\]

\paragraph{}Order $9$: found by a random search.
\[
\setlength{\arraycolsep}{3pt}\scriptsize
\begin{array}{rrrrrrrrr}
4 & 8 & 6 & 5 & 1 & 2 & 7 & 3 & 0\\
3 & 7 & 5 & 8 & 2 & 0 & 1 & 6 & 4\\
8 & 1 & 7 & 2 & 5 & 3 & 4 & 0 & 6\\
7 & 5 & 0 & 3 & 6 & 4 & 2 & 1 & 8\\
5 & 0 & 8 & 1 & 7 & 6 & 3 & 4 & 2\\
2 & 6 & 1 & 7 & 4 & 5 & 0 & 8 & 3\\
1 & 3 & 4 & 6 & 0 & 8 & 5 & 2 & 7\\
6 & 4 & 2 & 0 & 3 & 7 & 8 & 5 & 1\\
0 & 2 & 3 & 4 & 8 & 1 & 6 & 7 & 5
\end{array}
\]

\paragraph{}Order $10$: the class family with $k = 2$, $m = 5$, splits $s_r = 1$, $s_c = 2$, shifts $t(0, 0) = 0$, $t(0, 1) = 2$, $t(1, 0) = 1$, $t(1, 1) = 1$.
\[
\setlength{\arraycolsep}{3pt}\scriptsize
\begin{array}{rrrrrrrrrr}
0 & 1 & 2 & 3 & 4 & 6 & 5 & 8 & 7 & 9\\
6 & 7 & 3 & 4 & 0 & 1 & 2 & 9 & 8 & 5\\
7 & 8 & 4 & 0 & 1 & 2 & 3 & 5 & 9 & 6\\
8 & 9 & 0 & 1 & 2 & 3 & 4 & 6 & 5 & 7\\
9 & 5 & 1 & 2 & 3 & 4 & 0 & 7 & 6 & 8\\
5 & 6 & 9 & 8 & 7 & 0 & 1 & 2 & 3 & 4\\
1 & 2 & 5 & 9 & 8 & 7 & 6 & 3 & 4 & 0\\
2 & 3 & 6 & 5 & 9 & 8 & 7 & 4 & 0 & 1\\
3 & 4 & 7 & 6 & 5 & 9 & 8 & 0 & 1 & 2\\
4 & 0 & 8 & 7 & 6 & 5 & 9 & 1 & 2 & 3
\end{array}
\]

\paragraph{}Order $12$: $k = 3$, $m = 4$, splits $2$, the opposite class field of Section~\ref{sec:rem}, shifts $t(g, b) = -g \bmod 2$.
\[
\setlength{\arraycolsep}{3pt}\scriptsize
\begin{array}{rrrrrrrrrrrr}
0 & 1 & 2 & 3 & 5 & 4 & 7 & 6 & 8 & 9 & 10 & 11\\
1 & 2 & 3 & 0 & 6 & 5 & 4 & 7 & 9 & 10 & 11 & 8\\
2 & 3 & 4 & 5 & 11 & 10 & 0 & 1 & 6 & 7 & 8 & 9\\
3 & 0 & 5 & 6 & 8 & 11 & 1 & 2 & 7 & 4 & 9 & 10\\
4 & 5 & 6 & 7 & 9 & 8 & 11 & 10 & 0 & 1 & 2 & 3\\
5 & 6 & 7 & 4 & 10 & 9 & 8 & 11 & 1 & 2 & 3 & 0\\
6 & 7 & 8 & 9 & 2 & 3 & 5 & 4 & 10 & 11 & 0 & 1\\
7 & 4 & 9 & 10 & 3 & 0 & 6 & 5 & 11 & 8 & 1 & 2\\
8 & 9 & 10 & 11 & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7\\
9 & 10 & 11 & 8 & 1 & 2 & 3 & 0 & 5 & 6 & 7 & 4\\
10 & 11 & 0 & 1 & 7 & 6 & 9 & 8 & 2 & 3 & 4 & 5\\
11 & 8 & 1 & 2 & 4 & 7 & 10 & 9 & 3 & 0 & 5 & 6
\end{array}
\]

\paragraph{}Order $14$: the class family with $k = 2$, $m = 7$, splits $s_r = 2$, $s_c = 3$, shifts $t(0, 0) = 0$, $t(0, 1) = 2$, $t(1, 0) = 2$, $t(1, 1) = 1$.
\[
\setlength{\arraycolsep}{3pt}\scriptsize
\begin{array}{rrrrrrrrrrrrrr}
0 & 1 & 2 & 3 & 4 & 5 & 6 & 9 & 8 & 7 & 11 & 10 & 13 & 12\\
1 & 2 & 3 & 4 & 5 & 6 & 0 & 10 & 9 & 8 & 12 & 11 & 7 & 13\\
9 & 11 & 10 & 5 & 6 & 0 & 1 & 2 & 3 & 4 & 13 & 12 & 8 & 7\\
10 & 12 & 11 & 6 & 0 & 1 & 2 & 3 & 4 & 5 & 7 & 13 & 9 & 8\\
11 & 13 & 12 & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 8 & 7 & 10 & 9\\
12 & 7 & 13 & 1 & 2 & 3 & 4 & 5 & 6 & 0 & 9 & 8 & 11 & 10\\
13 & 8 & 7 & 2 & 3 & 4 & 5 & 6 & 0 & 1 & 10 & 9 & 12 & 11\\
7 & 9 & 8 & 12 & 11 & 10 & 13 & 0 & 1 & 2 & 3 & 4 & 5 & 6\\
8 & 10 & 9 & 13 & 12 & 11 & 7 & 1 & 2 & 3 & 4 & 5 & 6 & 0\\
2 & 3 & 4 & 7 & 13 & 12 & 8 & 11 & 10 & 9 & 5 & 6 & 0 & 1\\
3 & 4 & 5 & 8 & 7 & 13 & 9 & 12 & 11 & 10 & 6 & 0 & 1 & 2\\
4 & 5 & 6 & 9 & 8 & 7 & 10 & 13 & 12 & 11 & 0 & 1 & 2 & 3\\
5 & 6 & 0 & 10 & 9 & 8 & 11 & 7 & 13 & 12 & 1 & 2 & 3 & 4\\
6 & 0 & 1 & 11 & 10 & 9 & 12 & 8 & 7 & 13 & 2 & 3 & 4 & 5
\end{array}
\]

\section*{Use of AI}
AI tools (Claude by Anthropic and Codex by OpenAI) were used in the course of this research to explore mathematical
ideas, develop and check proofs, implement and test computations, and prepare the manuscript. The author critically
reviewed the mathematical arguments and references, cross-checked the computer-assisted results as described in
Sections~\ref{sec:rules}, \ref{sec:main} and~\ref{sec:rem}, and takes full responsibility for the content.

{\small\raggedright

}

\begin{thebibliography}{10}

\bibitem{AW}
Jack Allsop and Ian~M. Wanless.
\newblock Latin squares without proper subsquares.
\newblock Preprint, arXiv:2310.01923, 2023.
\newblock URL: \url{https://arxiv.org/abs/2310.01923}.

\bibitem{AM}
Lars~D{\o}vling Andersen and Eric Mendelsohn.
\newblock A direct construction for {L}atin squares without proper subsquares.
\newblock In {\em Algebraic and Geometric Combinatorics}, volume~65 of {\em
  North-Holland Mathematics Studies}, pages 27--53. North-Holland, 1982.
\newblock \href {https://doi.org/10.1016/S0304-0208(08)73251-1}
  {\path{doi:10.1016/S0304-0208(08)73251-1}}.

\bibitem{EG}
J.~R. Elliott and P.~B. Gibbons.
\newblock The construction of subsquare free {L}atin squares by simulated
  annealing.
\newblock {\em Australasian Journal of Combinatorics}, 5:209--228, 1992.
\newblock URL: \url{https://ajc.maths.uq.edu.au/v5.p209}.

\bibitem{Heinrich}
Katherine Heinrich.
\newblock Latin squares with no proper subsquares.
\newblock {\em Journal of Combinatorial Theory, Series A}, 29(3):346--353,
  1980.
\newblock \href {https://doi.org/10.1016/0097-3165(80)90029-1}
  {\path{doi:10.1016/0097-3165(80)90029-1}}.

\bibitem{HeinrichSurvey}
Katherine Heinrich.
\newblock Latin squares with and without subsquares of prescribed type.
\newblock In J.~D{\'e}nes and A.~D. Keedwell, editors, {\em Latin Squares: New
  Developments in the Theory and Applications}, volume~46 of {\em Annals of
  Discrete Mathematics}, pages 101--147. North-Holland, 1991.
\newblock \href {https://doi.org/10.1016/S0167-5060(08)70964-6}
  {\path{doi:10.1016/S0167-5060(08)70964-6}}.

\bibitem{LP}
Thomas Lesgourgues and Luke Postle.
\newblock A combinatorial proof of {H}ilton's conjecture and beyond.
\newblock Preprint, arXiv:2609.28966, 2026.
\newblock URL: \url{https://arxiv.org/abs/2609.28966}.

\bibitem{MWW}
Barbara Maenhaut, Ian~M. Wanless, and Bridget~S. Webb.
\newblock Subsquare-free {L}atin squares of odd order.
\newblock {\em European Journal of Combinatorics}, 28(1):322--336, 2007.
\newblock \href {https://doi.org/10.1016/j.ejc.2005.07.002}
  {\path{doi:10.1016/j.ejc.2005.07.002}}.

\bibitem{WanlessHome}
Ian~M. Wanless.
\newblock Home page.
\newblock \url{https://users.monash.edu.au/~iwanless/}.
\newblock Accessed 1 December 2026.

\bibitem{W01}
Ian~M. Wanless.
\newblock Latin squares with one subsquare.
\newblock {\em Journal of Combinatorial Designs}, 9(2):128--146, 2001.
\newblock \href
  {https://doi.org/10.1002/1520-6610(2001)9:2<128::AID-JCD1003>3.0.CO;2-C}
  {\path{doi:10.1002/1520-6610(2001)9:2<128::AID-JCD1003>3.0.CO;2-C}}.

\bibitem{W04}
Ian~M. Wanless.
\newblock Diagonally cyclic {L}atin squares.
\newblock {\em European Journal of Combinatorics}, 25(3):393--413, 2004.
\newblock \href {https://doi.org/10.1016/j.ejc.2003.09.014}
  {\path{doi:10.1016/j.ejc.2003.09.014}}.

\end{thebibliography}
\end{document}